\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\mk}[1]{\hypersetup{pdfauthor={Mingon Kim},pdftitle={#1}}\title{#1}\author{Mingon Kim\\[2pt]\small Independent researcher, Busan, Republic of Korea}\date{}}
\newcommand{\eps}{\varepsilon}
\mk{A residue restriction for length-480 Littlewood polynomials of order thirteen}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $F$ be a Littlewood polynomial of length $480$ with a zero of order
at least thirteen at $1$ and at least eight at $-1$. We show that
each signed coefficient sum modulo eight vanishes. The argument uses congruences for signed class sums
and a finite collection of integer separation certificates. In the
associated equipowerful partition, each of the eight residue classes
splits into two sets of thirty elements. The existence question at
length $480$ remains open in this work.
\end{abstract}

\section{The conditional restriction}
Write $F(X)=\sum_{i=0}^{479}\eps_i X^i$ with $\eps_i\in\{-1,1\}$.
For an integer $p>0$, define
\[
 D_p(r)=\sum_{\substack{0\le i<480\\ i\equiv r\bmod p}}\eps_i,\qquad
 W(f)=\sum_{i=0}^{479}\eps_i f(i).
\]
A zero at $1$ of order at least $m$ amounts to cancellation of every
polynomial moment of degree less than $m$, by the falling factorial
basis. See \cite{BGPW} for the connection with equipowerful partitions.
The Equipow project \cite{EP} restricts the multiplicity at $-1$ in the
order-thirteen problem to the interval from two to eight. We treat
the upper endpoint.

\begin{theorem}\label{main}
Suppose $A(X)=(1-X)^{13}(1+X)^8$ divides $F(X)$. Then
$D_8(r)=0$ for $0\le r<8$. Each of these classes contains exactly thirty coefficients of either sign.
\end{theorem}
The theorem concerns the case of two prescribed orders. It does not
exclude a sign polynomial of order thirteen, nor does it require any
reflection symmetry. The source files contain a Lean proof of both
assertions starting with a polynomial over $\mathbb Z$.
\section{The eight residue classes}
Put $A(X)=\sum_{k=0}^{21}a_k X^k$ and $F=AQ$ with
$Q=\sum_{j=0}^{458}q_jX^j$. For a weight $f$ put
$Lf(j)=\sum_{k=0}^{21}a_k f(j+k)$. The identity
\begin{equation}\label{shift}
                 W(f)=\sum_{j=0}^{458}q_j Lf(j)
\end{equation}
lets us verify congruences by checking $459$ shifted sums.
Write $e_r(i)={\bf1}_{i\equiv r\bmod 8}$ and $b_r=e_r+e_{r+4}$
for $0\le r<4$. Every $Lb_r(j)$ is divisible by $512$,
as the reduction of $A$ modulo $X^4-1$ has coefficients
$(-512,512,512,-512)$. Since $|W(b_r)|\le120$, this gives
$D_8(r+4)=-D_8(r)$.

The parity of each coefficient gives one further bit of precision.
For an integer weight $f$ and an even modulus $M$, start with
$\lambda_i=0$ for $459\le i<480$ and proceed downwards from $j=458$.
Choose $\lambda_j\in\{0,1\}$ to make
$L(f+(M/2)\lambda)(j)$ zero modulo $M$. This is possible when the
sum before the choice is divisible by $M/2$, since $a_0=1$.
If $\sum\lambda_i$ is even then $W(\lambda)$ is even, whence
\eqref{shift} gives $M\mid W(f)$. The four successful tests are
\[
\begin{array}{c|l}
 M& f\\ \hline
 32&e_0\\
 65536&1024(e_0-e_1)-400b_0+624b_1\\
 65536&1024(e_0-e_2)-1024b_0+224b_1\\
 65536&1024(e_0-e_3)-464b_0-560b_1 .
\end{array}
\]
The supplied binary vectors permit direct verification without repeating
the search. Hence $32\mid D_8(0)$ and $D_8(r)\equiv D_8(0)\pmod{64}$
for $1\le r\le3$. All four entries lie between $-60$ and $60$.
They are therefore all zero or all have modulus $32$. In the latter
case change every sign if necessary to make $D_8(0)=32$.

\section{Enumerating the other margins}
For the remaining tests we apply \eqref{shift} directly. It suffices to
check each column of the following table on all $459$ translates of $A$.
For the second column take the individual residue indicators. For the
third take the linear combinations of indicators displayed there.
\[
\begin{array}{c|c|l}
 p & \text{divisor of each }D_p(r)&\text{additional constraints}\\\hline
 5 &125&\\
 6 &27& \sum_{j=0}^2 jD_6(2j+e)\equiv0\pmod{81}\\
 7 &49&\\
 11&11& \sum_{j=0}^{10}jD_{11}(j)\equiv0\pmod{121}\\
 13&13&\\
 14&7& \sum_{j=0}^6 jD_{14}(2j+e)\equiv0\pmod{49}
\end{array}
\]
Here $e=0,1$. The sums of each row and each parity half for even
moduli vanish. A class of size $s$ has signed sum in
$\{-s,-s+2,\ldots,s\}$. Thus $D_5=0$, since $125>96$.
For $p=6$, each parity half is a triple of entries in $\{-54,0,54\}$.
A nonzero triple of total zero would use all three entries, violating
the congruence modulo $81$. Hence $D_6=0$.

For $p=14$ first enumerate the even entries $D_{14}(2j)$ and
the seven entries of $D_7$. Each missing odd entry follows uniquely
from $D_{14}(r)+D_{14}(r+7)=D_7(r)$ for $0\le r<7$.
Apply the parity and congruence conditions above. If a class $r$ is saturated, its signs are fixed. In its parity half use
the coordinate $t=\lfloor i/2\rfloor$ and $a=\lfloor r/2\rfloor$.
Evaluate $(t-a)^7-7t$ on the saturated class, and at the representative
$t\bmod7$ on every other class of that half. Use zero on the other
half. Equation~\eqref{shift} verifies divisibility by $343$ for this
piecewise weight, giving a test determined by the known signs and sums.
This reproduces the twenty ordered pairs of half profiles in
\cite{EP}.

For each half arrange its positive signs by row $t\bmod4$ and column
$t\bmod7$, $0\le t<240$. For each nonempty row set $I$ the demand
cannot exceed $\sum_j\min(C_j,N_{Ij})$, where $C_j$ is the total
number of positive signs required in column $j$ and $N_{Ij}$ counts
its available cells in those rows. A class of size $s$ and signed
sum $a$ requires $(s+a)/2$ positives. The $8\cdot20$ initial pairs
$(D_8,D_{14})$ give twenty pairs after this test. There are $2508$
choices for $D_{13}$ by the table and the zero total. We now exclude every one of
the $50{,}160$ combinations.

The formal checker uses $38$ fixed inequalities sufficient for the
capacity tests used here. For each chosen row set $I$ and column set
$J$, the signed sum over $I$ minus that over $J$ has modulus at most
the size of their symmetric difference. The checker verifies the
inequalities on the surviving candidates via their two indicator
functions. It needs only the implication from actual signs to the
stored lists.

\section{Integer separation}
Use the following $67$ functions on the positions $i$. The first
thirteen are $T_k((2i-479)/479)$, $0\le k\le12$, with $T_k$ the
Chebyshev polynomial of the first kind. The next eight multiply the
first eight functions by $(-1)^i$. The rest are the residue indicators
for moduli $5,6,8,14,13$, in this order. For a vector $y$ of integer
weights let $w_y$ be their linear combination. Its signed sum $B_y$
is the scalar product with the prescribed margins, with zeros for
the first $21$ coordinates by the two order conditions. Necessarily
\begin{equation}\label{dual}
               |B_y|\le\sum_{i=0}^{479}|w_y(i)|.
\end{equation}
The certificate uses $5810$ rows. We evaluate the inequalities after
clearing the denominator $479^{12}$ whenever a polynomial weight is
used. Two profiles survive. With zero-based indexing in
\texttt{CardData.lean}, their row and column indices are $(4,2053)$
and $(4,2078)$.

For $d_r=D_{11}(r)$ and a nonzero integer $v$ we have the further bound
\[
        v d_r\le B_y+\sum_{i=0}^{479}
        |v{\bf1}_{i\equiv r\bmod11}-w_y(i)|.
\]
In the first case two such bounds give $-9\le d_7\le9$, impossible
for an odd multiple of eleven. In the second case the bounds are
\[
\begin{array}{c|rrrrrrrrrrr}
 r &0&1&2&3&4&5&6&7&8&9&10\\\hline
 \text{lower}&-11&-10&-9&-10&-10&-11&-14&-24&-9&-26&-27\\
 \text{upper}&14&21&10&10&9&10&11&28&25&9&23
\end{array}
\]
The first seven entries must vanish. We have $d_8=11$, $d_9=-11$
and $d_7=-d_{10}=\pm11$. The first moment is $-3d_7-11$,
which is never zero modulo $121$, contradicting the table. This
excludes the nonzero alternative and proves Theorem~\ref{main}.

\clearpage
\section{Formal verification and reproducibility}
The Lean proof uses the degree, the coefficient signs and divisibility
by $A$ as its only mathematical hypotheses. The optimization program that
found the separating rows is outside the proof. A row is used only
after its inequality has been checked. The code tests the vanishing
of each of the $21$ scaled polynomial moments by \eqref{shift} and
the actual margin values by the residue indicators.

\begin{center}\small
\begin{tabular}{ll}
\toprule
Step & Declaration in the namespace \texttt{Cards}\\
\midrule
Polynomial to shifted sums & \texttt{from\_factor}\\
Dichotomy modulo eight & \texttt{alternatives}\\
Both complete lists & \texttt{completeU}, \texttt{completeV}\\
Projection and integer bounds & \texttt{projection}, \texttt{eliminate}\\
Zero signed sums & \texttt{littlewood480}\\
Equal class sizes & \texttt{thirty\_each}\\
\bottomrule
\end{tabular}
\end{center}
The accompanying source archive includes all twenty local Lean
modules and the exact certificate data. The command
\texttt{python3 check\_lean.py} builds them in dependency order in
a fresh object directory with Lean and mathlib 4.19.0. The finite
checks use \texttt{native\_decide} and therefore rely on Lean's native
evaluation mechanism. The independent integer replay
\texttt{python3 -B verify.py} uses only Python's standard library.
\paragraph{Contributions.} Mingon Kim selected the research direction.
OpenAI Codex developed the proof, prepared the text and performed the checks.


\begin{thebibliography}{9}\small
\bibitem{BGPW} J. Buhler, S. Golan, R. Pratt and S. Wagon, Littlewood
polynomials, spectral-null codes, and equipowerful partitions,
\emph{Math. Comp.} \textbf{90} (2021), 1435--1453.
\href{https://doi.org/10.1090/mcom/3612}{doi:10.1090/mcom/3612}.
\bibitem{EP} S. Wagon, D. Reeves, Claude and Astra, \emph{Equipow}, section on the
\href{https://equipow.dreev.es/\#root480}{multiplicity restriction at 480},
with the \href{https://github.com/dreeves/equipow/blob/50c7b65365c826412126f54e35cf24d456da6a24/proofs/root480.py}{integer checker}
(accessed December 13, 2026).
\end{thebibliography}
\end{document}